\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,graphicx,booktabs,microtype,array}
\usepackage[letterpaper,textwidth=384pt,textheight=621pt,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194969}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Cutoff under one-sided Ramanujan bounds]{Cutoff under one-sided Ramanujan bounds:\\ biregular and regular graphs}
\author{Feiyan (Luka) Luo}
\address{Independent researcher, Luxembourg}
\date{31 December 2026}

\begin{document}
\begin{abstract}
We study cutoff for random walks on graphs of fixed degree that
satisfy only the upper half of the Ramanujan condition. For a
biregular bipartite graph with degrees $K+1>k+1\ge3$ whose
nonconstant biadjacency singular values are at most
$\sqrt K+\sqrt k$, with no lower bound on the positive ones, we
prove that the nonbacktracking walk on directed edges has total
variation cutoff with a bounded window. This removes the lower
bound from a recent theorem of Grenfell. The proof controls the
spectrum below the Ramanujan band uniformly; it also bounds the
dimension of the kernel of the biadjacency matrix on the side of
larger degree by a power of the size less than one, and gives the
Gaussian cutoff profile for the two-step simple random walk on
either side. For a $d$-regular graph with
$\lambda_2\le2\sqrt{d-1}$ and no condition on the negative
eigenvalues, we prove that every set of vertices grows at the rate
of the tree up to a constant fraction of the graph; by a theorem of
Altschuler this gives Gaussian cutoff for the half-lazy random walk. For
the nonbacktracking walk on such a graph we show that, from time
$\log_{d-1}n$ on, the law is exponentially close to the uniform
measure plus at most one alternating term, determined by the
smallest eigenvalue. Hence, for nonbipartite graphs, cutoff holds if
and only if $(1+\lambda_{\min}/d)\log n\to\infty$. In every degree we construct
graphs of this kind on which the nonbacktracking walk has no cutoff
and a prescribed exponential tail, while the half-lazy walk has
cutoff. Most of the main results are formalized in Lean~4 with
Mathlib, some of them as implications from the cited theorems that
they use.
\end{abstract}
\maketitle
\enlargethispage{6pt}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

\subsection{The question}
A sequence of finite Markov chains has \emph{cutoff} if its total
variation distance from stationarity, maximized over the starting
state, drops from near one to near zero in a time interval, the
\emph{window}, that is short compared with the time at which the
drop occurs. Lubetzky and Peres \cite{LP} proved that on every
nonbipartite Ramanujan graph of fixed degree $d=q+1$ the simple
random walk has cutoff with a Gaussian profile and the
nonbacktracking walk has cutoff at $\log_qn$, with corresponding
statements for bipartite graphs. The Ramanujan hypothesis in these
results is two-sided: every adjacency eigenvalue other than $\pm d$
lies in $[-2\sqrt q,2\sqrt q]$. For biregular bipartite graphs the
corresponding hypothesis, in the terminology of Evra, Feigon,
Maurischat and Parzanchevski \cite{EFMP}, is that the graph is
\emph{adj-Ramanujan}: every nonzero singular value of the
biadjacency matrix other than the largest lies in
$[\sqrt K-\sqrt k,\sqrt K+\sqrt k]$, where $K+1>k+1$ are the two
degrees.

The methods that produce Ramanujan graphs of all degrees, however,
give one side only. The interlacing families of Marcus, Spielman
and Srivastava \cite{MSS} and the coverings of Hall, Puder and Sawin
\cite{HPS} bound the new eigenvalues from above. For bipartite
regular graphs the spectrum is symmetric and nothing is lost, but
for a general regular graph they give $\lambda_2\le2\sqrt q$ and say
nothing about the negative eigenvalues, and for a biregular graph
they give the upper bound $\sqrt K+\sqrt k$ on the singular values
and no lower bound; such bigraphs are called \emph{weakly
Ramanujan} in \cite{EFMP}. This paper asks what remains of the
cutoff theorems under these one-sided hypotheses.

\subsection{Results for biregular graphs}
Let $X$ be a finite connected simple bipartite graph with degrees
$K+1$ on one side and $k+1$ on the other, where $K>k\ge2$ are
fixed, and with $n$ edges. Put $b=Kk$. Consider the nonbacktracking
walk on directed edges, with two steps as the unit of time, and let
$d(t)$ be its total variation distance from the uniform measure on
the edges of the current orientation, maximized over the starting
edge.

\begin{maintheorem}[Bounded window]\label{main:A}
If $X$ is weakly Ramanujan, then for all integers $t,h\ge0$
\[
   d(t)\ge1-\frac{b^t}{n},\qquad
   d(\lfloor\log_bn\rfloor+h)\le C_{K,k}\,k^{-h}.
\]
\end{maintheorem}

Thus the walk has cutoff at $\log_bn$ with a bounded window, with
no hypothesis on the girth, on the automorphisms, or on the
singular values below $\sqrt K-\sqrt k$. The lower bound is a count
of paths and holds for every bigraph with these degrees. The upper
bound is that of the theorem of Grenfell
\cite[Theorem~4]{Grenfell} for adj-Ramanujan bigraphs, where the
lower bound on the positive singular values is described as
essential to the argument. Singular values in
$(0,\sqrt K-\sqrt k)$ give the two-step walk negative eigenvalues
whose rates of decay fill a continuum of values slower than the
rate $b^{-1/2}$ of the band, and they can occur in any number.
Theorem~\ref{main:A} is Theorem~\ref{th:analytic}. By convexity it
also bounds the distance for the walk started at a vertex with a
uniform first step.

The proof gives information on this exceptional part of the
spectrum.

\begin{maintheorem}[Exceptional spectrum and vertex walks]\label{main:B}
Let $X$ be weakly Ramanujan with biadjacency matrix $M$, rows
indexed by the side of degree $K+1$.
\begin{enumerate}
\item $\dim\ker M^*\le C_{K,k}\,n^{2\log k/\log b}$, where the
exponent is less than one. More precisely,
for each fixed $\theta_0>0$ the spectral measure of $MM^*$ at every
vertex of that side gives mass at most $C_{\theta_0}n^{-2\theta_0/\log b}$ to the
squared singular values below the band whose parameter $\theta$,
defined in Section~\ref{sec:bi-exceptional}, is at least $\theta_0$.
\item Fix either side and $0<\xi\le1$, and consider the walk on
that side which at each tick stays with probability $1-\xi$ and
otherwise moves through a uniform neighbor to a uniform different
vertex of the same side; one value of $\xi$ gives two steps of
simple random walk. Its total variation distance at
time $\lfloor(\log_bn)/v+z\sqrt{\log_bn}\rfloor$ converges to
$\Phi(-zv^{3/2}/s)$ for every fixed real $z$, uniformly in the
starting vertex, where $v$ and $s^2$ are the speed and the variance
of the radial walk on the biregular tree and $\Phi$ is the standard
Gaussian distribution function.
\end{enumerate}
\end{maintheorem}

The first part is proved at the end of
Section~\ref{sec:bi-exceptional} and the second is
Corollary~\ref{cor:gaussian}. Section~\ref{sec:bi-family} gives an
infinite family of weakly Ramanujan bigraphs of degrees $(9,3)$,
obtained from an explicit seed on six and eighteen vertices by the
two-lifts of \cite{MSS}, each of which has a positive singular value
below the band. So the class covered by Theorem~\ref{main:A} is strictly
larger than the adj-Ramanujan class along an infinite sequence.

\subsection{Results for regular graphs}
Let $G$ be a finite connected simple $d$-regular graph on $n$
vertices, $d=q+1\ge3$ fixed, and assume only
\[
                 \lambda_2(A)\le2\sqrt q
\]
for its adjacency matrix $A$. Nothing is assumed about the negative
eigenvalues; the graph may be bipartite or close to bipartite. We
call such graphs \emph{one-sided Ramanujan}. Write $B(S,t)$ for the
set of vertices at distance at most $t$ from a set $S$.

\begin{maintheorem}[Long-range expansion]\label{main:C}
There is $c_d>0$ such that on every one-sided Ramanujan graph, for
every set $S$ of vertices and every integer $t\ge0$,
\[
          |B(S,t)|\ge\min\{3n/4,\ c_dq^t|S|\}.
\]
\end{maintheorem}

This property is called long-range expansion. It was introduced by
Altschuler, Dodos, Tikhomirov and Tyros \cite{ADTT1,ADTT2}, who
proved it for random regular graphs. Altschuler \cite{Alt} proved it
for two-sided Ramanujan graphs \cite[Theorem~1.7]{Alt} and proved
that it implies cutoff with the
Gaussian profile of the tree for the half-lazy simple random walk
\cite[Corollary~1.13]{Alt}. Together with that corollary,
Theorem~\ref{main:C} gives this cutoff, at time
$\frac{2d}{d-2}\log_qn$, on all one-sided Ramanujan graphs. By
\cite[Theorem~1.12]{Alt} the simple random walk itself has Gaussian
cutoff at $\frac{d}{d-2}\log_qn$ on one-sided Ramanujan graphs whose
smallest eigenvalue stays away from $-d$; this also uses Theorem~\ref{main:C}.
Theorem~\ref{main:C} is Theorem~\ref{th:oneside}.

For the nonbacktracking walk the negative eigenvalues do matter,
but only through the smallest one. Let $D(t)$ be the total
variation distance of the nonbacktracking walk on directed edges
from the uniform measure, maximized over the starting edge, and put
$\delta=1+\lambda_{\min}(A)/d$.

\begin{maintheorem}[One alternating mode]\label{main:D}
There are constants $\delta_0>0$, $C$ and $\zeta<1$ depending only
on $d$ such that on every one-sided Ramanujan graph the following
holds. If $\delta\ge\delta_0$, the law of the walk at time
$\lfloor\log_qn\rfloor+h$ from any starting edge is within $C\zeta^h$
of uniform in total variation. If $\delta<\delta_0$, the transition
matrix has a simple eigenvalue $-\rho$, where
$\rho=(|\lambda_{\min}|+\sqrt{\lambda_{\min}^2-4q})/(2q)$, and the
same bound holds after subtracting the corresponding term
$(-\rho)^tS\delta_e$, where $S$ is the spectral projection.
Consequently, along a sequence of nonbipartite one-sided Ramanujan
graphs the walk has cutoff if and only if $\delta\log n\to\infty$,
and then the window is $O(1+1/\delta)$ about $\log_qn$. On
vertex-transitive one-sided Ramanujan graphs the window is bounded,
where for bipartite graphs the distance is measured from the
uniform measure on the allowed orientation.
\end{maintheorem}

This is Theorem~\ref{th:slowmode} with its two corollaries. For
two-sided Ramanujan graphs the bounded window is due to Grenfell
\cite[Theorem~1]{Grenfell}. The alternating term is not an artifact
of the method:

\begin{maintheorem}[Prescribed tails]\label{main:E}
For every $d\ge3$ and every $\alpha\in[0,\infty]$ there are
nonbipartite one-sided Ramanujan graphs of degree $d$ and orders
$n\to\infty$ such that, for every fixed $s>1$,
\[
        D(\lfloor s\log_qn\rfloor)\longrightarrow\tfrac12e^{-\alpha s},
\]
with $e^{-\infty}=0$, while $D(\lfloor s\log_qn\rfloor)\to1$ for
$s<1$. For $\alpha=0$ there is a second scale: the distance stays
near $\frac12$ and decays as $\frac12e^{-s}$ at times
$s/(1-\rho)$, which are of order $n$. On the same graphs the
half-lazy simple random walk has Gaussian cutoff.
\end{maintheorem}

This is Theorem~\ref{th:seed} and Corollary~\ref{cor:anydegree}. The
graphs are built in two ways: from bipartite Ramanujan graphs with
twin vertices, using a construction of Grenfell
\cite[Theorem~2]{Grenfell}, and, in every degree, from a covering
with a prescribed number of edges inside the two sides of a
bipartition (Theorem~\ref{th:prescribed-defects}), using the
interlacing theorem of \cite{HPS}. Both are followed by the
two-lifts of \cite{MSS}. Proposition~\ref{prop:amplitude} shows
which part of the profile after the first scale is forced.

\subsection{Relation to earlier work}\label{sec:related}
\emph{Cutoff on Ramanujan graphs.} Cutoff for the simple and the
nonbacktracking walk on random regular graphs was proved by
Lubetzky and Sly \cite{LS}. Lubetzky and Peres \cite{LP} proved
cutoff for both walks on all two-sided Ramanujan graphs, with the
Gaussian profile for the simple walk and a window $O(\log\log n)$
for the nonbacktracking walk; other proofs and extensions are due to
Hermon \cite{Hermon}, Ozawa \cite{Ozawa}, Bordenave and Lacoin
\cite{BL}, and, for Ramanujan complexes and digraphs, Lubetzky,
Lubotzky and Parzanchevski \cite{LLP}. A bounded window for the
nonbacktracking walk was obtained by Nestoridi and Sarnak \cite{NS}
under a logarithmic lower bound on the girth, and by Grenfell
\cite[Theorem~1]{Grenfell} for all two-sided Ramanujan graphs.

\emph{Biregular graphs.} Evra, Feigon, Maurischat and Parzanchevski
\cite{EFMP} distinguish three conditions of increasing strength on
a bigraph: weakly Ramanujan, adj-Ramanujan, and Ramanujan. On
Ramanujan bigraphs they prove cutoff for the nonbacktracking walk
with a window $O(\log\log n)$ \cite[Theorem~4.13]{EFMP}, cutoff for
the simple random walk with a window $O(\sqrt{\log n})$
\cite[Corollary~4.14]{EFMP}, and a bounded window for the
nonbacktracking walk if in addition the girth is logarithmic
\cite[Theorem~4.16]{EFMP}. For left-transitive adj-Ramanujan
bigraphs they prove cutoff for the nonbacktracking walk under a
density hypothesis \cite[Theorem~4.17]{EFMP}: the
\emph{excessiveness} $\mathcal E_X=\dim\ker M^*$ is less than
$N_X^{\delta}$, where $\delta=2/(1+\log_kK)$ and $N_X$ is the
dimension of the kernel on the other side, which is of the order of
the number of vertices. Grenfell
\cite[Theorem~4]{Grenfell} proves the bounded window for all
adj-Ramanujan bigraphs, with no condition on the kernel and for
starts at an edge or at a vertex. Theorem~\ref{main:A} gives the
same bounds and removes the lower bound on the positive singular
values from the hypothesis. We use the two-time difference of
\cite{Grenfell} to pass from vertices to edges (the underlying
multiplier identity is \cite[Lemma~4.3]{NS}); the estimate on the exceptional spectrum in
Section~\ref{sec:bi-exceptional} is the new ingredient. The exponent
in the first part of Theorem~\ref{main:B} is the same $\delta$: on a
weakly Ramanujan bigraph $\mathcal E_X\le Cn^{\delta}$, which is the
density hypothesis of \cite[Theorem~4.17]{EFMP} up to the constant.
The other hypotheses of that theorem are not affected. For regular
graphs the corresponding count of exceptional eigenvalues, with a
loss $n^{\varepsilon}$, is \cite[Proposition~4.3]{GK}; the estimate
here is pointwise in the vertex and has no such loss. For the
simple random walk on the vertices, Grenfell
\cite[Theorem~6]{Grenfell} gives the Gaussian profile on
adj-Ramanujan bigraphs in a sharper form, with an error term; the
second part of Theorem~\ref{main:B} extends the limit, but not the
error term, to weakly Ramanujan bigraphs and to the lazy variants.
That weakly Ramanujan does not imply adj-Ramanujan is stated in
\cite{EFMP}. Given one weakly Ramanujan bigraph with a positive
singular value below the band, the two-lifts of \cite{MSS} produce
an infinite family at once, since the old spectrum persists; what
Section~\ref{sec:bi-family} supplies is such a seed.

\emph{One-sided hypotheses for regular graphs.} Hermon
\cite[Theorem~1.3]{Hermon} proves cutoff for the simple random walk
on nonbipartite graphs of fixed degree that are
\emph{asymptotically one-sided Ramanujan}, meaning that
$\lambda_2$ is at most the Ramanujan bound asymptotically and the
negative eigenvalues stay away from $-d$, under the additional
assumption that the number of cycles in balls of some diverging
radius is bounded. Golubev and Kamber \cite{GK} consider one-sided
Ramanujan graphs explicitly. They show that these graphs satisfy
the Sarnak--Xue density property, a bound $n^{2/p+\varepsilon}$ on
the number of exceptional eigenvalues at each depth $p$: since
$\operatorname{tr}A^k\ge0$ for odd $k$, the negative exceptional
eigenvalues cannot be numerous when there are no positive ones
\cite[Proposition~4.3]{GK}. They prove that families of expanders
with this property, where all nontrivial eigenvalues stay away from
$\pm d$, have optimal almost-diameter and cutoff for the simple
random walk from all but $o(n)$ starting vertices, and from every
vertex in the vertex-transitive case
\cite[Theorems~1.2 and~1.3]{GK}. The odd test of
Section~\ref{sec:bi-exceptional} is a local form of the same
observation: it uses the quadratic forms of an odd nonbacktracking
power on a vector and on its absolute value in place of the trace,
and it bounds the spectral measure of every vector, with no loss
$n^{\varepsilon}$ after filtering. This is what gives statements for
every set, every starting state and a bounded window. Altschuler
\cite{Alt} proves that long-range
expansion implies cutoff with the Gaussian profile, uniformly in
the starting vertex, for the simple random walk when the smallest
eigenvalue stays away from $-d$ \cite[Theorem~1.12]{Alt} and for
the half-lazy walk in general \cite[Corollary~1.13]{Alt}, and that
two-sided Ramanujan graphs are long-range expanders with the
constant $1/(16q)$ \cite[Theorem~1.7]{Alt}; the same paper shows
that long-range expansion does not imply the Ramanujan property.
Theorem~\ref{main:C} proves long-range expansion from the bound on
$\lambda_2$ alone, with a constant that we do not make explicit.
Combined with \cite{Alt} it gives the Gaussian cutoff of the
half-lazy walk on all one-sided Ramanujan graphs, and of the simple
random walk on those whose smallest eigenvalue stays away from
$-d$. Compared with \cite{Hermon} this needs the exact bound
$\lambda_2\le2\sqrt q$ rather than an asymptotic one, and no
assumption on cycles, and it gives the profile; compared with
\cite{GK} it holds for every starting vertex. Kahale
\cite{Kahale} bounds the expansion of small sets in terms of the
second largest eigenvalue alone; Theorem~\ref{main:C} concerns
balls of every radius, up to a constant fraction of the graph.

\emph{The nonbacktracking walk on one-sided Ramanujan graphs.} In
the search described below we did not find Theorem~\ref{main:D} or
Theorem~\ref{main:E}. For bipartite graphs the eigenvalue $-d$
produces the alternation between the two sides, which is accounted
for in \cite{LP} and \cite{Grenfell} by comparing with the uniform
measure on the allowed side. Theorem~\ref{main:D} shows that under
the one-sided bound there is at most one eigenvalue near $-d$ and
that its contribution is the only obstruction. For vertex-transitive
graphs, \cite{GK} gives cutoff for the simple random walk under the
one-sided bound when the graph is an expander, and Nestoridi and
Sarnak
\cite[Theorem~1.4]{NS} prove cutoff for the nonbacktracking walk on
two-sided expanders under a density hypothesis on the exceptional
eigenvalues. The
examples of Theorem~\ref{main:E} use the graphs with twin vertices
of \cite[Theorem~2]{Grenfell} and the one-sided coverings of
\cite{MSS,HPS}.

\emph{The preprint of Grenfell and the search.} The preprint
\cite{Grenfell} appeared on 29 December 2026 and was revised on 30
December; the present work builds on it. It states that it was
generated by an artificial-intelligence system and that its
mathematics has not been checked by a person. The only result of
\cite{Grenfell} on which a proof in this paper depends is the
existence of bipartite Ramanujan graphs with twin vertices, used in
the proof of Theorem~\ref{th:seed}; Corollary~\ref{cor:anydegree}
reaches the same conclusions in every degree without it, and the
identity for the two-time difference is proved in the text. Three
further preprints by the same author, dated 30 December 2026
\cite{GrenfellB,GrenfellC,GrenfellD}, concern two-sided hypotheses
and do not overlap with the results here. The statements about the
literature in this section rest on a search of arXiv, Hexagon and
Zenodo by keywords, and of the papers citing
\cite{LP,NS,EFMP,Alt}, made on 31 December 2026. The search was not
exhaustive.

\subsection{Method}
Both parts rest on one device. Let $Q_j$ be the transition matrix
that moves a vertex to the endpoint of a uniform nonbacktracking
path of length $j$ (of length $2j$ in a bigraph). On an eigenvector
it acts by an explicit combination $g_j$ of Chebyshev polynomials.
Inside the band the $g_j$ are bounded by a multiple of $j$; at an
exceptional eigenvalue, parametrized by $\cosh\theta$, they grow
like $e^{j\theta}$. Under a one-sided hypothesis the nontrivial
exceptional eigenvalues all lie on one side of the band. For odd $j$ the matrix
with multiplier $g_j$ is then entrywise nonpositive, while $g_j$ is
positive at the exceptional eigenvalues, and comparing its
quadratic forms on a
vector $f$ and on $|f|$, as Golubev and Kamber \cite{GK} do with the
trace, bounds the exceptional part of the spectral
measure of $f$ with weight $e^{2s\theta}$ by
$C(s\|f\|_2^2+b^s\|f\|_1^2/n)$. This \emph{odd test} loses a factor
$s$. To remove it we apply the test not to a point mass but to a
filtered vector, obtained with the function
\[
          F_a(w)=(1-w)^2\exp\Bigl(-a\,\frac{1+w}{1-w}\Bigr),
\]
which is bounded on the unit disk together with its derivative and
is exponentially small near $w=1$, that is, near the edge of the
band, where the odd test is weakest. The resulting inequality
bounds the filtered exceptional mass at parameter $a$ by a power
less than one of the same quantity at parameter $a/2$, and
iterating gives a bound independent of $n$. The estimate is then
transferred to directed edges by the two-time difference
$Z^j-Z^{j-2}$ of \cite{Grenfell}, and the filter, which is a causal
convolution in time with a zero-free symbol, is inverted on the
actual time series.

\subsection{Formal verification and the use of AI}
Theorem~\ref{main:A}, the first part of Theorem~\ref{main:B},
Theorem~\ref{main:C} and Theorem~\ref{main:D} except for its last
sentence have been formalized and proved in Lean~4 with Mathlib,
without hypotheses. Theorem~\ref{main:E}, for finite $\alpha$ in
every degree and for $\alpha=\infty$ in degrees three and four, and
the cutoff of the half-lazy walk are formalized as implications
from the theorems of \cite{Alt}, \cite{MSS} and \cite{HPS} that they
use, which are stated formally but not proved formally. The second
part of Theorem~\ref{main:B}, the infinite family of
Section~\ref{sec:bi-family} and Proposition~\ref{prop:amplitude} are
not formalized. Section~\ref{sec:formal} gives the details. The
sources accompany this paper.

This work was produced with extensive use of artificial-intelligence
systems. A statement is given before the references. The paper has
not yet been reviewed by experts, and the search for prior work
reported in Section~\ref{sec:related}, carried out on 31 December
2026, was not exhaustive.

\subsection{Conventions and organization}
Constants $c$, $C$ may change from line to line and depend only on
the degrees. Sections~\ref{sec:bi-result} to~\ref{sec:bi-family}
treat biregular graphs: the statement, the estimate on the
exceptional spectrum, the transfer to edges, the vertex walks and
the family of examples. Sections~\ref{sec:reg-result}
to~\ref{sec:prescribed-defects} treat regular graphs: expansion, the
filter for arbitrary vectors, the alternating mode, the examples
with a second scale, the possible amplitudes, and the construction
with prescribed defects. We abbreviate biregular bipartite graph to
\emph{bigraph}. The two parts use the notation customary for each
setting, and some letters change meaning between them: in the first
part $K$ and $k$ are the degrees minus one and $b=Kk$; in the
second part $q=d-1$, the letter $\mathcal K$ denotes the
nonbacktracking transition operator, and $b$, $k$ are used locally.
Inside a few proofs other letters are also reused with a local
meaning, which is stated where it is introduced.
Section~\ref{sec:formal} describes the formalization and
Section~\ref{sec:open} lists open problems.

\section{Weakly Ramanujan bigraphs: the bounded window}\label{sec:bi-result}
Let $X=(L\sqcup R,E)$ be finite, simple and connected,
of fixed degrees $K+1$ on $L$ and $k+1$ on $R$ with
$K>k\ge2$. Write $n=|E|$, $b=Kk$, $J=\log_b n$ and
let $M$ be the left-by-right incidence matrix. Use the
term weakly Ramanujan when the singular values of $M$
other than $\sqrt{(K+1)(k+1)}$ are at most $\sqrt K+\sqrt k$.
A nonbacktracking walk on directed edges advances to a
uniformly chosen outgoing edge other than the reverse.
At even times it stays on one orientation, with uniform
stationary measure $\pi$ there. Use pairs of transitions
as time units.

\begin{theorem}\label{th:analytic}
On every such weakly Ramanujan bigraph and for either
starting orientation, the worst-start total variation
distance satisfies
\[
    d(t)\ge 1-b^t/n,\qquad
    d(\lfloor J\rfloor+h)\le C_{K,k}\, k^{-h}
        \quad(t,h\ge0).
\]
Thus there is a bounded cutoff window without hypotheses
on the girth, transitivity or lower singular spectrum.
\end{theorem}

The lower bound counts possible paths, and the content of the
theorem is the upper bound. Odd times in individual steps follow
from the even ones by contraction and the same count, up to a
fixed factor.

The relation of this theorem to earlier results is described in
Section~\ref{sec:related}. In the theorems for adj-Ramanujan bigraphs quoted there, every
positive nonconstant singular value lies in the band
$[\sqrt K-\sqrt k,\sqrt K+\sqrt k]$.
Here the entire open interval $(0,\sqrt K-\sqrt k)$ is
allowed. In the two-step walk this introduces negative
eigenvalues with a continuum of possible decay rates
slower than the band rate $1/\sqrt b$. The argument
below controls them together, independently of the
number and multiplicities of these values.

\section{A uniform estimate on the exceptional spectrum}\label{sec:bi-exceptional}
\emph{Radial multipliers.}
Let $Q_j$ be the transition on $L$ obtained by choosing
a uniform nonbacktracking path of $2j$ steps.
Write $A=MM^*-(K+1)I$ and $\kappa=(K+1)k$.
Then $Q_0=I$, $Q_1=A/\kappa$, and
\[
        A Q_j=Q_{j-1}+(k-1)Q_j+b Q_{j+1}
                         \qquad (j\ge1).
\]
Indeed these coefficients count inward, lateral and
outward moves on the biregular covering tree, and
the resulting endpoints are uniform on their spheres.
This count gives the recurrence for $Q_jA$. By induction each
$Q_j$ is then a polynomial in $A$, so $Q_j$ and $A$ commute and
the displayed order holds as well.

At a squared singular value $\lambda^2$ on $L$, including
zero, set
\[
 y=(K+k-\lambda^2)/(2\sqrt b),\qquad
 c(y)=\frac{K-1}{K+1}y-\frac{(k-1)\sqrt{K/k}}{K+1}.
\]
Write $T_j,U_j$ for the two Chebyshev families, with
$U_{-1}=0$. The multiplier of $(-\sqrt b)^j Q_j$ is
\[
           g_j(y)=T_j(y)+c(y)U_{j-1}(y).
\]
Indeed $g_0=1$, $g_1=\sqrt b(K+1-\lambda^2)/\kappa$,
and the normalized recurrence has coefficient $2y$.
Note $c(1)>0$ since $K>k$.

\subsection{Odd tests at two scales}
Let $t=\lfloor J\rfloor$.
Write $\nu_f$ for the spectral measure on the left side
with weights given by the squared coordinates of a real
vector $f$ in a left singular basis. Thus $\nu_x$ denotes
$\nu_{\delta_x}$. All vector norms use counting measure.
For $y>1$ set
\[
        y=\cosh\theta,\qquad w=e^{-\theta},\qquad
              0<\theta\le\tfrac12\log(K/k).
\]

For every integer $s\ge1$ and real $f$,
\begin{equation}\label{eq:signed}
      \int_{y>1} e^{2s\theta}\,d\nu_f
       \le C\big(s\|f\|_2^2+b^s\|f\|_1^2/n\big).
\end{equation}
Indeed the matrix with multiplier $g_{2s-1}$ is
entrywise nonpositive. The sum of its quadratic forms
on $f$ and $|f|$ is therefore nonpositive. On $y>1$
the multiplier dominates a fixed positive multiple of
$e^{2s\theta}$ by the hyperbolic cosine term. On the band
it is $O(s)$, and the constant-line contribution has
absolute value at most $C b^s\|f\|_1^2/n$.
In particular
\begin{equation}\label{eq:crude}
         \int_{y>1} e^{2t\theta}\,d\nu_x\le C t .
\end{equation}
Here and below one may assume $t$ sufficiently large.

For $0<a\le1$ define on the open unit disk
\[
     \psi(w)=\frac{1+w}{1-w},\qquad
     F_a(w)=(1-w)^2\exp(-a\psi(w)).
\]
The exponential factor has modulus at most one. On the
exceptional range $y>1$ one has $\psi(w)\ge 2/\theta$. Consider
\[
  M_x(a)=\int_{y>1} e^{2t\theta} F_a(w)^2\,d\nu_x .
\]
The aim is a bound independent of $n$ at $a=1$. The
parameter will be halved repeatedly while the graph
and the vertex stay fixed.

\paragraph{Polynomial approximation.}
For an integer $r$ large enough let $m=\lfloor r/5\rfloor$
and $H_a(w)=\exp(-a\psi(w))$. Replace $H_a$ by
$2S_{2m}H_a-S_m H_a$, where $S_j$ multiplies the coefficient
of $w^i$ by $(1-i/j)_+$. This is a polynomial of degree
less than $2m$, of disk supremum at most three, preserving
coefficients through degree $m$. Indeed $S_j$ is convolution
with the Fej\'er probability kernel on every smaller circle.
Multiply the polynomial by $(1-w)^2$ and write the result
as $F_{a,r}(w)=\sum_{i=0}^{m'} c_i w^i$ with $m'\le r/2$.
Its supremum is at most twelve. Cauchy--Schwarz on the
remaining coefficients, using the unit Hardy $H^2$ norm
bound on $H_a$, gives
\begin{equation}\label{eq:tail}
    |F_{a,r}(e^{-\theta})-F_a(e^{-\theta})|
          \le C \theta^{3/2} e^{-m\theta}.
\end{equation}
Indeed the geometric tail costs at most
$e^{-m\theta}/\sqrt{1-e^{-2\theta}}$ before multiplication
by $(1-w)^2$. The reversed polynomial
$w^{m'}F_{a,r}(1/w)$ also has supremum at most twelve by
the maximum principle.

\paragraph{The filtered input.}
Take $1\le s\le t/8$ and $r=t-s$. Define $f$ by applying
to $\delta_x$ the multiplier
\[
    H(y)=\sum_{i=0}^{m'} c_i
                 \big(g_{r-i}(y)-g_{r-i-2}(y)\big).
\]
The stochastic representation of $g_j$ gives
$\|f\|_1\le C b^{r/2}$ by the geometric series and
$|c_i|\le12$. Also $|H(y)|\le C$ on $[-1,1]$.
In fact for $y=\cos\phi$ the difference at index $j$
is
\[
       -2\sin\phi\sin((j-1)\phi)
                      +2 c(y)\cos((j-1)\phi).
\]
Use the disk supremum of $F_{a,r}$, with both signs of
the phase. On the constant line the squared contribution
to $\|f\|_2^2$ is at most $C b^r/n\le C$.

On $y=\cosh\theta>1$ put
$A_\pm(y)=c(y)\pm\sinh\theta$. These are bounded and
$A_+\ge c(1)>0$. The exact expression is
\[
 H(y)= A_+(y)e^{(r-1)\theta}F_{a,r}(w)
                  +A_-(y)e^{-(r-1)\theta}F_{a,r}(1/w).
\]
Consequently
\begin{equation}\label{eq:input}
  \int_{y>1} e^{2s\theta}
       |H(y)- A_+(y)e^{(r-1)\theta} F_a(w)|^2
                     \,d\nu_x\le C.
\end{equation}
For the second term use the reversed polynomial and
$r-1-m'\ge s$. For the error in the first use
\eqref{eq:tail} and \eqref{eq:crude}, since
$t\sup_{\theta>0}\theta^3e^{-2m\theta}=O(1)$.

\paragraph{Closing the estimate.}
The lower bound on $A_+$ and \eqref{eq:input} give
\[
 M_x(a)\le C\left(1+\int_{y>1}e^{2s\theta}\,d\nu_f\right).
\]
On the other hand
\[
  \|f\|_2^2
    \le C\left(1+
          \int_{y>1}e^{2r\theta}F_a(w)^2\,d\nu_x\right)
    \le C\left(1+e^{-c_0\sqrt{as}} M_x(a/2)\right).
\]
For the second inequality the ratio of the integrands
is $\exp(-2s\theta-a\psi(w))\le e^{-4\sqrt{as}}$.
Apply \eqref{eq:signed} with this $f$, using the $\ell^1$
estimate on $f$. This yields
\[
     M_x(a)\le C s\big(1+e^{-c_0\sqrt{as}} M_x(a/2)\big).
\]
Choose $s=\lceil C_0 a^{-1}\log^2(2+M_x(a/2))\rceil$
with $C_0$ sufficiently large. When $s>t/8$, instead use
$M_x(a)\le Ct$ from \eqref{eq:crude}. In both cases
\[
    1+M_x(a)\le \frac{C'}a\sqrt{1+M_x(a/2)}
\]
by $\log^2(2+z)\le C\sqrt{1+z}$ for $z\ge0$. Taking
logarithms and iterating at $a=1,1/2,1/4,\ldots$ gives
\begin{equation}\label{eq:bootstrap}
       \sup_{x\in L} M_x(1)\le C'' .
\end{equation}
Indeed the additive logarithmic costs form a series
bounded by $C\sum_{i\ge0}(1+i)2^{-i}$, and the terminal
cost tends to zero at fixed graph by \eqref{eq:crude}.
\paragraph{A pointwise density consequence.}
For any fixed $\theta_0>0$, the function $F_1(e^{-\theta})$
is bounded below by a positive constant for
$\theta\ge\theta_0$. Thus \eqref{eq:bootstrap} implies
\[
      \nu_x\{y\ge\cosh\theta_0\}\le
         C_{\theta_0}n^{-2\theta_0/\log b}.
\]
Taking $\theta_0=\tfrac12\log(K/k)$ and summing over
$x$ gives $\dim\ker M^*\le C n^{2\log k/\log b}$
without any transitivity or girth assumption.

\section{The edge calculation}\label{sec:bi-edge}
On the unoriented edges let $\Pi_L,\Pi_R$ be the
orthogonal projections onto functions constant on the
stars of the indicated side. The two-step transition
from left-to-right oriented edges is
\[
 T=\left((1+1/k)\Pi_R-I/k\right)
   \left((1+1/K)\Pi_L-I/K\right).
\]
Reverse the factors for the other orientation. This follows
by averaging over all edges in a star except the current one.
The operator is doubly stochastic and has Euclidean norm
at most one.

\emph{The blocks.}
Embed functions from either side isometrically on edges
by dividing their star values by the square root of the
corresponding degree. The cross Gram matrix of the two
embeddings is $M/\sqrt{(K+1)(k+1)}$. By the singular
value decomposition each pair of corresponding vectors
with positive nonconstant singular value $\lambda$ spans a
two-dimensional reducing subspace for both projections.
Indeed the two unit images have this normalized inner
product and are orthogonal to the other pairs. The top
pair contributes just the constant line by connectedness.
Unpaired kernel vectors give lines on which $T$ acts
as $-1/k$ or $-1/K$. The common orthogonal complement
gives the scalar $1/b$.

On a two-dimensional block direct multiplication gives
\[
        \det T=1/b,\qquad \operatorname{tr}T=
                         (\lambda^2-K-k)/b.
\]
In particular for $Z=-\sqrt b\,T^*$ the determinant on
every two-dimensional block is one and the trace is $2y$.
Here the star denotes transpose. On the band $|y|\le1$,
Cayley--Hamilton gives
\[
        Z^j-Z^{j-2}=2T_{j-1}(y) Z-2T_{j-2}(y)I
           \qquad(j\ge2).
\]
Thus the difference has uniformly bounded norm.
Off the band the parameter is $y=\cosh\theta>1$.
Every nonconstant block of $T$ has both roots, or its
single scalar, of modulus at most $1/k$: the largest
possible modulus off the band occurs at $\lambda=0$.
For each remaining block $0<\lambda<\sqrt K-\sqrt k$
use the unit edge images $\ell,r'$ of a corresponding
left and right singular pair. Their inner product
$z=\lambda/\sqrt{(K+1)(k+1)}$ is bounded away from one.
Use the orthonormal basis $\ell,h$ with
$h=(r'-z\ell)/\sqrt{1-z^2}$. On this block let
$Z=-\sqrt b\,T^*$ and $y=\cosh\theta>1$. Its eigenvalues
are $e^\theta,e^{-\theta}$, and
\[
      Z^t=e^{-t\theta}I+U_{t-1}(y)(Z-e^{-\theta}I).
\]
Uniformly in these blocks
$\|(Z-e^{-\theta}I)h\|\le C z$. Indeed at $z=0$
the two projections are onto the two coordinate axes,
and the second coordinate has eigenvalue
$\sqrt b/K=e^{-\theta}$ for $Z$. The entries of the
projections and $e^{-\theta}$ are smooth near zero
because $K>k$. Away from zero the estimate follows from
boundedness. The argument is the same for the reversed
factor order.
\subsection{Transfer to edges and recovery of actual times}
Write $F_1(w)=\sum_{i\ge0}a_i w^i$. An important reason for
the prefactor $(1-w)^2$ is
\[
       F_1'(w)=-2(2-w)\exp(-\psi(w)).
\]
Hence $\sum i^2 |a_i|^2\le C$ by Parseval on circles and
$\sum |a_i|\le C$ by Cauchy--Schwarz. In particular there
is no growth cost for truncating this series at any index.

\begin{proof}[Proof of Theorem~\ref{th:analytic}]
Throughout the proof $t=\lfloor J\rfloor$, as in
Section~\ref{sec:bi-exceptional}, and we may assume that $t$ is
large. Use $Z=-\sqrt b\,T^*$ with $T$ on either orientation of
edges, and $\xi=\delta_e-\pi$. Let $Z^i\xi=0$ for negative
indices solely as a convention in the next sum. We claim
\begin{equation}\label{eq:edge-filter}
       \left\|\sum_{i=0}^t a_i
                     (Z^{t-i}-Z^{t-i-2})\xi\right\|_2\le C .
\end{equation}
On in-band blocks each difference has bounded operator
norm by the Chebyshev formula above. This also handles the
common orthogonal and right-only lines by direct
contraction, since $\sqrt b/K<1$.

On a positive low singular block, write $w=e^{-\theta}$.
In the terms with $j=t-i\ge2$ use
\[
 Z^j-Z^{j-2}=(w^j-w^{j-2})I
                        +(w^{1-j}+w^{j-1})(Z-wI).
\]
The terms with $j=0,1$ have bounded norm. After summation
the displayed expression is
\[
          e^{(t-1)\theta}F_1(w)(Z-wI)+O(1)
\]
in operator norm, uniformly in the block. Indeed the
decreasing powers are bounded by absolute summability,
and the missing tail of the increasing powers costs at most
$\sum_{i\ge t-1}|a_i|$. On a left-only line the same
estimate holds with $Z=e^\theta=\sqrt b/k$.

The
second column of $Z-wI$ in the basis $\ell,h$ has norm
$O(\lambda)$ and the first has bounded norm. At an edge
joining $x$ to $v$ the squared contribution of the main
terms is bounded after summation by
\[
        C\left(M_x(1)+\sum_{x'\sim v}M_{x'}(1)\right).
\]
This uses $M^*f=\lambda g$ on each singular pair, so
$\lambda^2 |g(v)|^2\le(k+1)\sum_{x'\sim v}|f(x')|^2$.
The left-only lines cost at most $C M_x(1)$. The uniform
remainder costs $O(1)$ by orthogonality. This proves
\eqref{eq:edge-filter} by \eqref{eq:bootstrap}.

Put $X_i=(T^*)^i\xi$ for $i\ge0$, zero for $i<0$.
For
\[
       P(z)=(1-z^2/b)F_1(-z/\sqrt b)
                  =\sum_{i\ge0}p_i z^i
\]
form $Y_j=\sum_{i=0}^j p_i X_{j-i}$. Multiplication by
$(-\sqrt b)^t$ gives exactly the sum in
\eqref{eq:edge-filter}, so $\|Y_t\|_2\le C b^{-t/2}$.
At all earlier indices $\|Y_j\|_1\le C$ since
$|p_i|\le C b^{-i/2}$.

For $h\ge0$ one has the exact recursion
\[
 Y_{t+h}=(T^*)^h Y_t+
       \sum_{j=1}^{h}p_{t+j}(T^*)^{h-j}\xi .
\]
On nonconstants $\|(T^*)^h\|_2\le C k^{-h}$. Indeed on
two-dimensional blocks the two roots have modulus at
most $1/k$ and product $1/b<1/k^2$. Where a root is
close to this maximal modulus the roots are uniformly
separated, and elsewhere the usual triangular bound
has strictly smaller exponential rate. The scalar blocks
satisfy the same estimate. Thus
\[
 \|Y_{t+h}\|_1\le\sqrt n\,\|Y_{t+h}\|_2\le C k^{-h},
\]
using $k<\sqrt b$.

Finally $P(z)$ is nonzero on $|z|<\sqrt b$, so the
coefficients $q_i$ of its reciprocal satisfy
$|q_i|\le C_R R^{-i}$ for any fixed $k<R<\sqrt b$.
The identity $X_{t+h}=\sum_{i=0}^{t+h} q_iY_{t+h-i}$
and the two bounds on $Y$ imply
\[
 \|X_{t+h}\|_1\le C_R'\left(
       \sum_{i=0}^{h}R^{-i}k^{-(h-i)}+
       \sum_{i>h} R^{-i}\right)
              \le C'' k^{-h}.
\]
This proves the theorem.
\end{proof}
\section{Walks on the vertices of a bigraph}\label{sec:bi-vertex}

Fix either side of the bigraph and call its degree $D+1$,
the opposite degree $e+1$, so $De=b$. At each tick
stay with probability $1-\xi$ and with probability
$\xi$ move through a uniformly chosen neighbor to a
uniformly chosen \emph{different} vertex on the starting
side. Take $0<\xi\le1$ fixed. The choice $\xi=e/(e+1)$
gives two steps of ordinary simple random walk on the bigraph. For
$\xi=1/2$ and girth greater than four this is the
half-lazy simple walk on the common-neighbour graph.
Without the girth restriction the rule retains the
multiplicities of length-two paths.

\begin{corollary}\label{cor:gaussian}
In the setting of Theorem~\ref{th:analytic}, put
\[
   p_+=\frac{\xi b}{(D+1)e},\qquad
   p_-=\frac{\xi}{(D+1)e},\qquad
   v=p_+-p_-,\qquad s^2=p_++p_- -v^2 .
\]
At $t=\lfloor J/v+z\sqrt J\rfloor$ ticks the total variation distance
to uniformity on the chosen side converges to
\[
                       \Phi(-z v^{3/2}/s),
\]
where $\Phi$ is the standard Gaussian distribution
function. The limit is uniform over starting vertices for
each fixed real $z$.
\end{corollary}

\begin{proof}
Lift the walk to the biregular covering tree and measure
its radius $R_t$ in pairs of tree edges. At a positive
radius one move is inward, $e-1$ are lateral, and $b$
are outward, giving the probabilities in the statement.
At zero a nonholding move is outward. Couple the radial
walk to independent identically distributed increments with probabilities $p_+,p_-$ for
$+1,-1$ and otherwise zero, changing the move at zero
as needed. The change there is nonnegative and bounded
by two. The free walk has positive speed, so the radial
walk visits zero only finitely many times almost surely.
It follows that $(R_t-tv)/(s\sqrt{t})$ tends in law to a
standard Gaussian.

By symmetry conditional on $R_t=j$, the lifted endpoint
is uniform on the radius-$j$ sphere. Its projection has
the law of the endpoint of the nonbacktracking walk of
$2j$ steps from the starting vertex. For $j>0$, choose
the first directed edge uniformly and use $j-1$ pairs
of edge steps followed by one edge step and projection
to the head. Uniformity on the appropriate orientation
gives uniformity of this head. Thus at every
$j\ge J+w$ the conditional distance is $o(1)$ by
Theorem~\ref{th:analytic}, choosing $w=J^{1/4}$. On the other hand all spheres through radius
$J-w$ project to a set of at most $O(b^{J-w})=o(n)$
vertices. These upper and lower bounds and the radial
central limit theorem give the formula.
\end{proof}
\section{A family outside the positive lower band}\label{sec:bi-family}
We give a small seed and a sequence of lifts showing that the
weakly Ramanujan class differs from the adj-Ramanujan class
along an infinite sequence. The lifts need not be transitive.

Use six left vertices $0,\ldots,5$ and nine partitions
into two triples. Specify the triple containing zero in
each partition by its other two members. Use the pairs
$12,13,14,15$ each twice and $23$ once. Each triple in
each partition gives a separate right vertex joined to
its three members. This is a simple $(9,3)$-bigraph,
even when two right vertices have the same neighbors.
Direct multiplication gives
\[
 MM^*=\begin{pmatrix}
9&8&3&3&2&2\\
8&9&2&2&3&3\\
3&2&9&5&4&4\\
3&2&5&9&4&4\\
2&3&4&4&9&5\\
2&3&4&4&5&9
\end{pmatrix}.
\]
Its characteristic polynomial is
$(x-27)(x-12)(x-4)^2(x^2-7x+4)$.
All nonconstant roots lie below $18$, while the smallest
positive one is $(7-\sqrt{33})/2<2$. The required squared
band for adj-Ramanujan would be $[2,18]$.

Apply the signing theorem of Marcus, Spielman and Srivastava
\cite[Theorem~5.3]{MSS} at each stage.
The universal covering tree has spectral radius
$\sqrt8+\sqrt2$. Bipartiteness makes the signed spectrum
symmetric. Thus one can take a two-sheeted lift whose new
singular values obey the same upper bound. The old spectrum
persists on sheet sums, and the simplicity of the top
singular value ensures connectedness. Every level therefore
retains the strictly positive exception below the lower
band.

\section{Regular graphs with a one-sided bound: expansion}\label{sec:reg-result}
Let $d=q+1\ge3$ be fixed and let $A$ be adjacency
on a finite connected simple $d$-regular graph of order $n$.
Assume only
\begin{equation}\label{eq:oneside}
                \lambda_2(A)\le2\sqrt q .
\end{equation}
There is no restriction on the negative eigenvalues.
The graph may be bipartite. Norms without a probability
subscript use counting measure.

\begin{theorem}\label{th:oneside}
There is $c_d>0$ such that under \eqref{eq:oneside},
for every vertex set $S$ and integer $t\ge0$,
\[
          |B(S,t)|\ge \min\{3n/4,\ c_d q^t |S|\}.
\]
In particular the class of graphs satisfying \eqref{eq:oneside}
has long-range expansion in the sense of \cite{Alt}.
\end{theorem}
This is the one-sided version of
\cite[Theorem 1.7]{Alt}. Its consequence for the
half-lazy simple walk follows from
\cite[Corollary 1.13]{Alt}: cutoff occurs at
$(2d/(d-2))\log_q n$ with the tree Gaussian profile
on the square-root window. We deal separately with
the nonbacktracking walk, which can have a slow
alternating mode.

\section{A signed filter for arbitrary input vectors}\label{sec:reg-filter}
The following argument uses the odd-test principle of
Section~\ref{sec:bi-exceptional}.
We give the approximation step directly by truncating
an absolutely summable power series, and use an arbitrary
input vector. In particular a uniform measure on a set
need not be treated by summing estimates on individual
vertices.

Let $Q_j$ denote the endpoint matrix of a uniform
nonbacktracking path of $j$ edges with $Q_0=I$.
Use the spectral variable $y=-\lambda/(2\sqrt q)$,
the matrix $Y=-A/(2\sqrt q)$ and the notation
\[
 g_j(y)=T_j(y)+c(y)U_{j-1}(y),\qquad
 c(y)=\frac{q-1}{q+1}y .
\]
Here $T_j,U_j$ are the Chebyshev polynomials of the
first and second kinds and $U_{-1}=0$.
Then $g_j(Y)=(-\sqrt q)^j Q_j$ by the path recurrence,
since $Q_1=A/d$ and
$qQ_{j+1}=A Q_j-Q_{j-1}$ for $j\ge1$.
Put $g_i=0$ at negative indices in the finite sums below.

For $0<a\le1$ introduce coefficients by
\[
       F_a(w)=(1-w)^2\exp\left(-a\frac{1+w}{1-w}\right)
                         =\sum_{i\ge0}c_i(a) w^i .
\]
On the open unit disk both $F_a$ and $F'_a$ are bounded
uniformly: the derivative equals
$-2(1-w+a)\exp(-a(1+w)/(1-w))$.
Parseval on concentric circles, then Cauchy--Schwarz,
give
\begin{equation}\label{eq:tailsum}
   \sum_{i\ge0}|c_i(a)|\le C,\qquad
   \sum_{i>m}|c_i(a)|\le C/\sqrt{m+1}.
\end{equation}
Write $H_{r,a}(y)=\sum_{i=0}^r c_i(a)
(g_{r-i}(y)-g_{r-i-2}(y))$.

\begin{theorem}\label{th:vector}
For all real vectors $f$ and integers $t\ge0$,
\begin{align}
 \int_{y>1}e^{2t\theta} F_1(e^{-\theta})^2\,d\nu_f
  &\le C_d\left(\|f\|_2^2+q^t\|f\|_1^2/n\right),
                         \label{eq:tailvector}\\
 \|H_{t,1}(Y)f\|_2
  &\le C_d\left(\|f\|_2+q^{t/2}\|f\|_1/\sqrt n\right),
                         \label{eq:filtervector}
\end{align}
where $\nu_f$ is the spectral measure of $Y$ at $f$
and $y=\cosh\theta$ on $y>1$.
\end{theorem}

\begin{proof}
Fix $t$ and rescale to $\|f\|_2\le1$,
$q^{t/2}\|f\|_1\le\sqrt n$. All spectral parameters
above one have $0<\theta\le(\log q)/2$.
For every $s\ge1$ and arbitrary real $v$ we have
\begin{equation}\label{eq:signedregular}
 \int_{y>1} e^{2s\theta}\,d\nu_v
           \le C_d\big(s\|v\|_2^2+q^s\|v\|_1^2/n\big).
\end{equation}
Indeed $g_{2s-1}(Y)$ is entrywise nonpositive.
Its two quadratic forms on $v$ and $|v|$ sum to a
nonpositive number. On the exceptional range $y>1$ its
multiplier is at least $c_d e^{2s\theta}$.
On $[-1,1]$ the absolute multiplier is $O_d(s)$.
The only remaining line is constant by \eqref{eq:oneside},
and costs $O_d(q^s\|v\|_1^2/n)$. This proves the estimate.
In particular $\int_{y>1} e^{2t\theta}\,d\nu_f\le C(t+1)$.

For $j\ge2$ the difference $g_j-g_{j-2}$ is bounded
uniformly on $[-1,1]$ by the Chebyshev identities.
On $y=\cosh\theta>1$ it is exactly
\[
  A_+(y)e^{(j-1)\theta}+A_-(y)e^{-(j-1)\theta},
       \qquad A_\pm(y)=c(y)\pm\sinh\theta .
\]
Both coefficients are bounded and $A_+$ is bounded
away from zero. By \eqref{eq:tailsum} for $r\ge2$,
\[
  H_{r,a}(y)=A_+(y)e^{(r-1)\theta}F_a(e^{-\theta})+O_d(1)
                                                  \quad(y>1).
\]
For a \emph{weighted} error estimate we instead truncate
the defining sum at $i=\lfloor r/2\rfloor$, writing
the truncated multiplier as $\widetilde H_{r,a}$.
For $r$ large this gives
\begin{align*}
  \left|\widetilde H_{r,a}(y)
       -A_+(y)e^{(r-1)\theta}F_a(e^{-\theta})\right|
  &\le C\left(e^{-(r/2-1)\theta}
       +r^{-1/2}e^{(r-1)\theta-\lfloor r/2\rfloor\theta}\right).
\end{align*}
Multiply the square by $e^{2s\theta}$ for
$1\le s\le t/8$, $r=t-s$, and integrate on $y>1$.
The first term costs $O(1)$ by $r/2-1\ge s$.
The second costs $O((t+1)/r)=O(1)$ by the crude
bound for $f$. Bounded $t$ are immediate throughout.

Set $M(a)=\int_{y>1}e^{2t\theta}F_a(e^{-\theta})^2\,d\nu_f$
and $v=\widetilde H_{r,a}(Y)f$.
The last bound gives
$M(a)\le C(1+\int_{y>1} e^{2s\theta}\,d\nu_v)$.
The absolute column sums of $Q_j$ equal one, so
$\|v\|_1\le Cq^{r/2}\|f\|_1$.
On the band the truncated multiplier is bounded, and
the constant line costs $O(q^r\|f\|_1^2/n)=O(1)$
in squared norm. On the exceptional range use the same
approximation and
\[
    e^{-2s\theta} F_a(e^{-\theta})^2
     \le e^{-4\sqrt{as}} F_{a/2}(e^{-\theta})^2 .
\]
Indeed $(1+e^{-\theta})/(1-e^{-\theta})\ge2/\theta$.
Thus \eqref{eq:signedregular} gives
\[
             M(a)\le Cs(1+e^{-4\sqrt{as}}M(a/2)).
\]
Choose $s=\lceil C_0 a^{-1}\log^2(2+M(a/2))\rceil$
with $C_0$ large. If $s>t/8$ use $M(a)\le C(t+1)$
instead. In both cases
\[
           1+M(a)\le C a^{-1}\sqrt{1+M(a/2)} .
\]
Iteration after taking logarithms gives $M(1)\le C$,
since $\sum_{i\ge0}2^{-i}(1+i)$ converges and at each
fixed graph and time $M(a)$ is uniformly bounded.
This proves \eqref{eq:tailvector}. The full multiplier
estimate, the band bound and the constant projection
give \eqref{eq:filtervector}.
\end{proof}

\section{Expansion of every set}\label{sec:reg-expansion}
\begin{proof}[Proof of Theorem~\ref{th:oneside}]
The polynomial $H_{t,1}$ has degree at most $t$.
Its value on the constant line, divided by $(-\sqrt q)^t$,
converges to
\[
             (1-q^{-1})F_1(-q^{-1/2})>0.
\]
Indeed on the constant vector every $Q_j$ acts by one,
and the missing second terms for the last two indices
give a vanishing error. Thus for every sufficiently
large $t$ and every nonempty $S$ the vector
$w=H_{t,1}(Y){\bf1}_S$ has
\[
 |\langle {\bf1},w\rangle|\ge c q^{t/2}|S|,\qquad
     \|w\|_2^2\le C(|S|+q^t|S|^2/n).
\]
Its support lies in $B(S,t)$. Cauchy--Schwarz yields
$|B(S,t)|\ge c'\min(n,q^t|S|)$.
For bounded $t$ the same follows by reducing $c'$.
Neither the positivity of $w$ nor transitivity of the
graph was used.

To raise the saturation level, use the uniform one-sided
gap $\gamma=1-2\sqrt q/d>0$. Every set $A_0$ of size
at most $3n/4$ has at least $\gamma |A_0|/4$ neighbors
outside it: apply the gap inequality to its indicator
and divide the crossing edge count by $d$. Consequently
a set of size at least $c'n$ reaches $3n/4$ within
a fixed number $b_d$ of additional ball steps.
For $t\ge b_d$, distinguish whether $q^{t-b_d}|S|$
is at least $n$. In the first case apply this expansion
from $B(S,t-b_d)$, and in the second use its lower
bound $c'q^{t-b_d}|S|$. Reducing the final constant
also covers $t<b_d$ and the empty set.
\end{proof}

The same argument has a useful weighted form. If a
probability law $\xi$ is supported on $S$ and has
collision probability $\|\xi\|_2^2$, then
\[
   |B(S,t)|\ge c_d\min\{n,q^t/\|\xi\|_2^2\}.
\]
This follows by applying the same test to $\xi$.
It is a consequence rather than an improvement of
the uniform-set estimate.

\section{An alternating mode on directed edges}\label{sec:reg-slow}
Let $\mathcal K$ be the transition operator of the nonbacktracking walk on
directed edges: $(\mathcal KF)(e)$ is the average of $F$ over the $q$
directed edges that follow $e$ without reversing it. Write $N=nd$, let $\pi$ be
uniform on these edges and set $t_*=\lfloor\log_q n\rfloor$.
In this section $\mathcal K^*$ denotes the transpose for counting
measure. Set $\delta=1+\lambda_{\min}(A)/d$.

\begin{theorem}\label{th:slowmode}
There are constants $\delta_0>0$, $C<\infty$ and
$0<\zeta<1$ depending only on $d$ with the following
properties under \eqref{eq:oneside}.
If $\delta<\delta_0$ put
\[
       \rho=\frac{|\lambda_{\min}|+
             \sqrt{\lambda_{\min}^2-4q}}{2q}.
\]
Then $-\rho$ is a simple eigenvalue of $\mathcal K^*$, with
spectral projection $S$ (not necessarily orthogonal).
For every directed edge $e$ and every integer $h\ge0$,
\begin{align}
 \big\|(\mathcal K^*)^{t_*+h}\delta_e-\pi
            -(-\rho)^{t_*+h}S\delta_e\big\|_1
                              &\le C\zeta^h,\label{eq:slow}\\
            \rho^{t_*}\|S\delta_e\|_1&\le C .
\end{align}
For $\delta\ge\delta_0$ the first bound holds with
the entire $S$ term omitted. For bipartite graphs
$\rho=1$ and the stationary and alternating terms
sum to the uniform law on the allowed orientation.
\end{theorem}

\begin{lemma}\label{lem:simple-bottom}
Under \eqref{eq:oneside} there is $\delta_0>0$ depending only on
$d$ such that at most one adjacency eigenvalue, counted with
multiplicity, satisfies $\lambda/d<-1+\delta_0$.
\end{lemma}
\begin{proof}
Write $\gamma=1-2\sqrt q/d$ and choose
$\delta_0=\gamma/10^4$. Work with uniform probability
on vertices. For each unit real vector $f$ in the
indicated spectral space, the gap and the edge inequality
$(|u|-|v|)^2\le(u+v)^2$ imply
$\operatorname{Var}(|f|)\le\delta_0/\gamma$.
Consequently $\||f|-1\|_2^2\le 2\delta_0/\gamma$.
If the dimension were at least two, apply the resulting
concentration to orthonormal $f,g$ and $(f+g)/\sqrt2$.
There would be a point where all three absolute values
belong to $[0.9,1.1]$ by a union bound, which is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:slowmode}]
For a unit adjacency eigenvector $f$ in counting norm
let $f^-(u,v)=f(u)$ and $f^+(u,v)=f(v)$.
The two lifts have norms $\sqrt d$ and correlation
$\lambda/d$. The planes spanned by $f^-,f^+$ are pairwise orthogonal
for an orthonormal eigenbasis and reduce $\mathcal K$. Indeed
\[
  \mathcal K^*f^+=f^-,\qquad \mathcal K^*f^-=(\lambda f^--f^+)/q.
\]
Reversal gives the corresponding action of $\mathcal K$.
On the remaining orthogonal complement both star sums
vanish and $\mathcal K^*$ acts as minus reversal divided by $q$.
On each two-dimensional block put $Z=-\sqrt q \mathcal K^*$;
then
$Z^2-2yZ+I=0$. The constant and possible alternating
lines come from $\pm d$.

Put $X_i=(\mathcal K^*)^i(\delta_e-\pi)$ for $i\ge0$ and zero
for $i<0$. Let
\[
 p(z)=(1-z^2/q)F_1(-z/\sqrt q)=\sum_{j\ge0}p_j z^j,
        \qquad Y_i=\sum_{j=0}^i p_j X_{i-j}.
\]
We first prove
\begin{equation}\label{eq:onesmooth}
                         \|Y_{t_*}\|_2\le C/\sqrt n.
\end{equation}
After multiplication by $(-\sqrt q)^{t_*}$ the filter
is the sum with coefficients $c_j(1)$ of the differences
$Z^{t_*-j}-Z^{t_*-j-2}$, negative indices interpreted
as zero. On the band these differences are bounded in
operator norm by
\[
 Z^i-Z^{i-2}=2T_{i-1}(y)Z-2T_{i-2}(y)I\qquad(i\ge2)
\]
and $\|Z\|\le\sqrt q$. This is the two-time device of
\cite{Grenfell}. The reversal complement is also bounded.

On an exceptional eigenvalue $\lambda<-2\sqrt q$, put
$w=e^{-\theta}$, $y=\cosh\theta$. For $i\ge2$,
\[
 Z^i-Z^{i-2}
       =(w^i-w^{i-2})I+(w^{1-i}+w^{i-1})(Z-wI).
\]
This follows by evaluating on both roots and also applies
on the alternating line. The sum at $t_*$ is therefore
\[
    w^{1-t_*} F_1(w)(Z-wI)+O_d(1)
\]
in operator norm, by \eqref{eq:tailsum}. In particular
the omitted growing terms, after multiplying by
$w^{1-t_*}$, have total bounded modulus.

There is no loss of uniformity as $\lambda$ approaches
$-d$. On the block put $z=\lambda/d$, and use the
normalized difference and sum of the two lifts as our
orthonormal basis. The first column of $Z-wI$ is
bounded, the second has norm at most $C\sqrt{1+z}$.
In fact
\[
   (\mathcal K^*+q^{-1}I)(f^-+f^+)=d(1+z)f^-/q
\]
and $w-q^{-1/2}=O_d(1+z)$, by smoothness near
$z=-1$ and boundedness elsewhere. Thus applying $Z-wI$
to the projection of $\delta_{(x,x')}$ costs at most
$C(|f(x)|+|f(x')|)$. At $z=-1$ there is only the
difference column. By orthogonality and
\eqref{eq:tailvector} at the two vertices, the growing
terms applied to the initial vector have bounded sum
of squared norms. This proves \eqref{eq:onesmooth}.

On the mean-zero space, excluding the indicated slow
projection if present, the powers of $\mathcal K^*$ have
operator norm at most $C\gamma_0^h$ for a fixed
$\gamma_0<1$. This follows by the block decomposition,
the formula for the two roots, and uniform triangularization
on blocks of dimension at most two. The two eigenvalues
in a slow block are separated by a fixed positive amount,
so its slow projection has uniformly bounded Euclidean norm.
In the slow case $\rho\ge\rho_0>q^{-1/2}$ for a fixed
$\rho_0$ and
\[
       S Y_{t_*}=(-\rho)^{t_*}
         \left(\sum_{i=0}^{t_*}p_i(-1/\rho)^i\right)S\delta_e .
\]
The partial sum is bounded away from zero for all large $n$,
since $p$ has no zeros in $|z|<\sqrt q$ and the arguments
lie in a compact subinterval. Cauchy--Schwarz and
\eqref{eq:onesmooth} give the claimed slow amplitude
bound. All finite exceptions can be absorbed in the
constants.

Write $\bar X_i,\bar Y_i$ for the sequences with $S$
removed, or the original ones if it is absent.
At $0\le i\le t_*$ we have
$\|\bar X_i\|_1\le C\rho_0^{i-t_*}$ by the amplitude
bound, hence the same for $\bar Y_i$ by $\sum_i |p_i|\rho_0^{-i}<\infty$.
For $h\ge0$ use
\[
 \bar Y_{t_*+h}=(\mathcal K^*)^h\bar Y_{t_*}
        +\sum_{j=1}^h p_{t_*+j}
             (\mathcal K^*)^{h-j}(I-S)(\delta_e-\pi),
\]
setting $S=0$ in the case of no slow mode.
Since $|p_i|\le C q^{-i/2}$, the bound in Euclidean
norm followed by Cauchy--Schwarz yields
$\|\bar Y_{t_*+h}\|_1\le C\gamma_1^h$ for any fixed
$\gamma_1\in(\max(\gamma_0,q^{-1/2}),1)$.
The coefficients of $1/p$ are $O_R(R^{-i})$ for
$1/\rho_0<R<\sqrt q$. Invert the causal convolution
and use the preceding estimates separately before and
after $t_*$. This gives \eqref{eq:slow}, increasing
$\zeta$ above $\max(\gamma_1,1/R)$ if necessary.
\end{proof}

\begin{corollary}\label{cor:onesnb}
On a sequence of nonbipartite graphs satisfying
\eqref{eq:oneside}, the directed-edge walk has
total variation cutoff if and only if
\[
                  \delta\log n\longrightarrow\infty .
\]
In that case, for every fixed $\eta\in(0,1)$ the distance falls
from $1-\eta$ to $\eta$ within $O_{d,\eta}(1+1/\delta)$ steps
about $\log_q n$. In particular
a uniform negative-end gap gives a bounded window.
\end{corollary}
\begin{proof}
Where the slow mode is present, $1-\rho\asymp_d\delta$
by the quadratic formula and the nonzero derivative at
$\lambda=-d$. Thus at $t_*+h$ the distance is at most
$C(\zeta^h+e^{-c\delta h})$. The elementary support
bound $1-q^t/N$ proves sufficiency.
If $\delta\log n$ stays bounded on a subsequence,
then $\rho\to1$. Testing the eigenfunction of $\mathcal K$
of eigenvalue $-\rho$ with maximum absolute value one
gives worst-start distance at least $\rho^t/2$. Along that
subsequence the time $t_{1/4}$ at which the distance first falls
below $1/4$ is $O(1/\delta)$ by the upper bound. Consequently the
distance at time $2t_{1/4}$ stays bounded away from zero. This
rules out cutoff.
\end{proof}

\begin{corollary}\label{cor:transitive}
If the graph is also vertex-transitive, the nonbacktracking
walk has a bounded total variation window about $\log_q n$,
comparing with the uniform measure on the allowed orientation in
the bipartite case.
\end{corollary}
\begin{proof}
Whenever $\delta<\delta_0$, simplicity of the smallest
eigenvalue implies that the absolute values of the
coordinates of a corresponding real eigenvector are
constant by transitivity. With entries normalized to
$\pm1$, the eigenvalue is $-d+2j$ for an integer $j\ge0$,
counting neighbors of matching sign. Thus the graph
is bipartite or $\delta\ge2/d$. Apply the theorem.
\end{proof}

\section{A family with a tunable second scale}
\label{sec:near}

We now use the twin construction of
\cite[Theorem 2]{Grenfell} to show that the negative
end of the spectrum, which is absent from \eqref{eq:oneside}, can
make an arbitrarily large difference to the nonbacktracking walk.
All graphs below are simple. The lifts are shown to exist; no
efficient way of finding them is claimed.

\begin{theorem}\label{th:seed}
Fix $d=3$ or $4$, and $\alpha\in[0,\infty]$.
There exist connected, nonbipartite, $d$-regular graphs
satisfying \eqref{eq:oneside}, of orders $n\to\infty$,
such that $1-\rho\to0$ and
$(1-\rho)L\to\alpha$, where $L=\log_q n$.
The worst-start directed-edge total variation distance
$D$ satisfies, for every fixed $s>0$, $s\ne1$,
\[
 D(\lfloor sL\rfloor)\ \longrightarrow\
 \begin{cases}
  1,&s<1,\\
  \tfrac12 e^{-\alpha s},&s>1,
 \end{cases}
\]
with the usual convention for $\alpha=\infty$.
For $\alpha=0$ there is also a later scale: for every
fixed $s>0$,
\[
        D\big(\lfloor s/(1-\rho)\rfloor\big)
                       \longrightarrow\tfrac12 e^{-s}.
\]
In contrast, the half-lazy simple walk on these same
graphs has the Gaussian cutoff stated after
Theorem~\ref{th:oneside}.
\end{theorem}

\begin{proof}
\emph{The base.}
Write $r=2\sqrt{d-1}$. Begin with a bipartite
$d$-regular Ramanujan graph $B$ on $m+2$ vertices
with twins $u,w$ and common neighborhood $U$, where
$m$ tends to infinity. Such graphs exist by
\cite[Theorem 2 and p.~6]{Grenfell}.
Remove $u,w$, leaving adjacency $A'$. Add a cycle on
$U$, restoring both lost edges at each member. The cycle
creates no duplicate edges. For $d=4$, in the graph
before addition some two distinct members of $U$ are
in the same connected component. Indeed, in a component
meeting $U$ in $b$ vertices the difference of the two
part sizes times $d$ has absolute value $2b$ by degree
counting. Thus $b$ is even. Choose the cycle to join
such a pair. Its new edge and an old even path give an
odd cycle. For $d=3$ the triangle itself suffices.

For any real vector $f$ on the remaining vertices with
zero sum, set $z=\sum_{x\in U} f(x)$ and extend $f$ by
the common value $a$ on the twins. The upper spectral
bound on $B$ gives
\[
 f^\top A'f+4az
      \le r(\|f\|_2^2+2a^2)+(d-r)4a^2/(m+2).
\]
Taking $a=z/(r+2(d-r)/(m+2))$ leaves a saving of
$2z^2/(r+2(d-r)/(m+2))$ from $r\|f\|_2^2$.
The new cycle costs at most $2z^2/d$ since every
nonconstant eigenvalue of $C_3$ or $C_4$ is nonpositive.
The saving covers the cost. This proves
\eqref{eq:oneside}, and hence also connectivity.

Denote the new graph by $B_0$ and its lower-end gap
by $\delta$. The old bipartition signs give
$0<\delta\le4/m$, since only $d$ edges are monochromatic.
In fact $\delta\asymp_d 1/m$. To see the lower bound,
normalize a real bottom eigenfunction $f$ by
$m^{-1}\sum f^2=1$. The argument of
Lemma~\ref{lem:simple-bottom} gives
\[
   m^{-1}\sum_x (|f(x)|-1)^2\le 2\delta/\gamma,
       \qquad \gamma=1-r/d.
\]
If some $|f(x)|<1/2$, this proves the lower bound.
Otherwise an edge of equal signs exists by
nonbipartiteness, and $md\delta=\sum_{xy\in E(B_0)}
(f(x)+f(y))^2\ge1$.

\emph{Amplifying the volume.}
Starting from $B_0$, repeat the two-lift theorem of
\cite[Theorem 5.3]{MSS} any $j\ge0$ times.
The new eigenvalues are bounded above by $r$ at
each step and all old eigenvalues persist, so every
lift is connected. For large $m$ the old bottom
eigenvalue is in the interval of
Lemma~\ref{lem:simple-bottom}. Hence it remains the unique bottom
eigenvalue, and bipartiteness cannot arise. Its
eigenfunction on every lift is the pullback of $f$.
In particular $\rho$ is unchanged and $1-\rho\asymp_d 1/m$.
We have $n=m2^j$. Take $j=0$ for $\alpha=0$,
$j=\lfloor\alpha/((1-\rho)\log_q2)\rfloor$ for
$0<\alpha<\infty$, and $j=m^2$ for $\alpha=\infty$.

\emph{The amplitude.}
First on the base, $\|f\|_\infty=1+o(1)$.
Indeed, for the half-lazy simple walk $P$,
$P|f|\ge(1-\delta/2)|f|$. At $k=\lceil C_d\log m\rceil$
the positive gap and laziness give
$\|P^k |f|\|_\infty\le1+\sqrt m(1-\gamma/2)^k=1+o(1)$
for sufficiently large $C_d$, while $k\delta=o(1)$.
This sup norm is preserved on all lifts. Use $f$ also
for its pullback. On a directed edge $e=(x,y)$ put
\[
 b=-\rho,\qquad z=-1/(q\rho),\qquad
 a(e)=\frac{f(y)-z f(x)}{1-z/b}.
\]
For $F(x,y)=f(y)$ the recurrence for $\mathcal K^t F$ has roots
$b,z$, with values $f(x),f(y)$ at indices $-1,0$.
Thus $\mathcal Ka=ba$ and
\[
         (\mathcal K^t F)(e)=b^t a(e)+z^t(F(e)-a(e)).
\]
The coefficients are bounded uniformly. Taking
$t=\lfloor\sqrt m\rfloor$ shows
$\|a\|_\infty\le1+o(1)$ by contraction.
With expectation over uniform directed edges,
$\mathbb E(f(x)+f(y))^2=2\delta$, so $a-F\to0$ in
$L^2$, as $b\to-1$. Hence $\mathbb E|a|\to1$,
$\mathbb E a^2\to1$, and $\|a\|_\infty\to1$.
For reversal $R$, $\mathbb E[a(Ra)]\to-1$ and
$\mathcal K^*=R\mathcal KR$. Consequently
\[
 S\delta_e=\frac{a(e)Ra}{\sum_{e'}a(e')(Ra)(e')},
 \qquad \max_e\|S\delta_e\|_1=1+o(1).
\]
Apply \eqref{eq:slow} to get, uniformly in $h\ge0$,
\[
       D(t_*+h)=\tfrac12(1+o(1))\rho^{t_*+h}
                         +O_d(\zeta^h).
\]
This gives all the asserted limits after the tree time.
Before it use the support bound $D(t)\ge1-q^t/(nd)$.
\end{proof}

The graphs above cannot be vertex-transitive for $m$
large, by the proof of Corollary~\ref{cor:transitive}. Their
second scale concerns the nonbacktracking walk on directed edges;
the half-lazy simple walk on the same graphs has cutoff.

\section{The possible residual amplitude}\label{sec:reg-amplitude}

There is a general restriction on the shape of the
profile after the first scale. Use the uniform measure
on directed edges when averaging over starts. The
following also specifies which part of the profile is
already universal.

\begin{proposition}\label{prop:amplitude}
Suppose \eqref{eq:oneside} holds and $\delta\to0$
through positive values. Write $D_{\rm av}$ for
the average of the individual starting distances
and $D$ for their maximum. Put $L=\log_q n$. Then uniformly for integers $h\ge0$
\begin{align*}
 D_{\rm av}(t_*+h)&=\tfrac12(1+o(1))\rho^{t_*+h}
                              +O_d(\zeta^h),\\
 D(t_*+h)&=\tfrac12 B_n\rho^h+O_d(\zeta^h),
 & (1-o(1))\rho^{t_*}\le B_n\le1+o(1).
\end{align*}
The first formula holds also for a uniform random start
with $o(1)$ interpreted in probability. In particular,
when $(1-\rho)L\to\alpha<\infty$ the possible subsequential
worst-start profiles at $sL$, $s>1$, have the form
$\tfrac12 B\exp(-\alpha(s-1))$, where
$e^{-\alpha}\le B\le1$. We do not assert attainability
of every such $B$.
\end{proposition}

\begin{proof}
Normalize $f$ in vertex probability norm as before, but
now on the original graph. The same $L^2$ estimates
for $a$ and $Ra$ hold without a bound on the maximum
of $f$. In particular $|a|\to1$ in $L^2$, and the
two signs of $a$ each have asymptotic mass $1/2$,
since $\mathbb E a=0$. The formula for $S\delta_e$
shows that its norm is $|a(e)|(1+o(1))$ uniformly.
Use \eqref{eq:slow} and take
$B_n=\rho^{t_*}\max_e\|S\delta_e\|_1$.
This proves the first assertions and the lower bound.

For the upper bound take an edge maximizing the norm
and $h\to\infty$ with $h(1-\rho)\to0$.
The signed approximation to the row in \eqref{eq:slow}
has density with respect to $\pi$ of the form
$1\pm B_n\rho^h Ra/\mathbb E|a|$.
If $B_n$ exceeds $1+\epsilon$ on a subsequence, its
negative part has integral bounded away from zero
by the two sign probabilities and concentration of
$|a|$. This contradicts the vanishing error to a
probability measure.
\end{proof}

\section{A prescribed number of edges breaking bipartiteness}
\label{sec:prescribed-defects}
Fix $d=q+1\ge3$ and put $\varrho=2\sqrt q$.
A modification of one bundle in a random covering produces the
following one-sided examples. The interlacing input is the
rank-one random unitary theorem of Hall, Puder and Sawin
\cite[Theorem 4.2]{HPS}. We use a deterministic matching on the
space of new coordinates after a rank-one increase of the actual
adjacency matrix.

\begin{theorem}\label{th:prescribed-defects}
Put $b=2d$ for $d\ge4$ and $b=30$ for $d=3$.
For all integers $l,a$ with $1\le a$ and $2a<l$ there exists a
connected simple nonbipartite $d$-regular graph on $n=bl$ vertices
with a balanced partition having precisely $a$ edges inside each
part, such that
\[
       \lambda_2(A)\le\varrho,\qquad
       c_d\,a/n\ \le\ 1+\lambda_{\min}(A)/d\
                         \le\ 8a/(dn)
\]
for a constant $c_d>0$. Deleting the $2a$ internal edges leaves a
bipartite graph with a uniform positive edge expansion constant.
\end{theorem}

\paragraph{Choosing the base.}
We need a connected simple bipartite $d$-regular graph $B$ of
order $b>4/(d-\varrho)$ with an edge $uv$ whose deletion leaves
a connected graph $B_0$, and such that
\begin{equation}\label{eq:base-lift-defect}
   A_B+(e_u-e_v)(e_u-e_v)^{\mathsf T}
               \ \le\ \varrho I\quad\text{on }\mathbf1^\perp .
\end{equation}
For $d\ge4$ use $K_{d,d}$ and any edge. The original form is
nonpositive on this subspace and the added norm is two.
Here $d-\varrho>2/d$.

For $d=3$ take the incidence graph of the $15$ edges of $K_6$ and
its $15$ perfect matchings. The row Gram matrix of the incidence
matrix is $3I$ plus adjacency of disjointness of edges. Writing
$D$ for the unsigned vertex-edge incidence matrix of $K_6$, the
latter adjacency is $\mathbf1\mathbf1^{\mathsf T}+I-D^{\mathsf T}D$.
Thus the row Gram matrix has eigenvalue nine on constants and
is at most $4I$ on their orthogonal complement. This proves
connectivity and $\lambda_2(A_B)\le2$. No edge of a regular
bipartite graph of degree at least two can be a bridge, since the
difference of the degree sums of the two parts in a resulting
component would be one in absolute value. For $R=(\varrho I-A_B)^{-1}$
on $\mathbf1^\perp$, the average of
$(e_u-e_v)^{\mathsf T}R(e_u-e_v)$ over edges is
\[
   \frac{2}{3b}\sum_{\lambda\ne3}
                   \frac{3-\lambda}{\varrho-\lambda}
       \ \le\ \frac{2}{3(\varrho-2)}<1 .
\]
This follows by summing the edge forms to the Laplacian and using
monotonicity of the ratio. One edge satisfies
\eqref{eq:base-lift-defect} by Cauchy--Schwarz. Also
$30>4/(3-2\sqrt2)$.

\paragraph{Replacing one bundle.}
Replace each vertex by a fiber of $l$ points. Over each edge of
$B_0$ put an independent uniform perfect matching between its
fibers. Over $uv$ use the following fixed perfect matching on
the union of its two fibers. On the first $2a$ points in each
fiber put $a$ internal pairs. For every remaining index join the
two copies of that index across the fibers. The resulting graph
is simple and $d$-regular. Let $A$ be its adjacency and $F$ the
matrix of just the fixed matching. Put
\[
  z=\frac{\sum_{j>2a}(e_{u,j}-e_{v,j})}{\sqrt{2(l-2a)}},
      \qquad A^+=A+2zz^{\mathsf T},
      \qquad F^+=F+2zz^{\mathsf T}.
\]
In particular $A\le A^+$ and the added term kills constants.
Since $Fz=-z$, on the two distinguished fibers $F^+$ is an
orthogonal involution. It fixes each fiber constant separately.
Thus $A^+$ preserves the old space of fiber constants, and in
normalized coordinates its old matrix is exactly the matrix in
\eqref{eq:base-lift-defect}.

Its orthogonal complement, the new space, has $r=l-1$ coordinates
per vertex of $B$. In suitable orthonormal bases chosen separately
in each fiber, the new part of $F^+$ is an ordinary perfect matching
on the two sets of $r$ coordinates together. Indeed the zero-sum
spaces on the last $l-2a$ indices are exchanged by the original
matching, giving $l-2a-1$ ordinary pairs. Within each fiber there
remain the zero-sum space on the first $2a$ indices and the line
contrasting the first and last sets of indices. This line is fixed:
the added rank-one term makes both last-set indicators fixed, and
both first-set indicators were already fixed. On the first-set
zero-sum space the eigenvalues $+1,-1$ have multiplicities $a-1,a$.
Including the contrast gives $a$ of each sign. Pairing the resulting
eigenvectors by normalized sum and difference gives $a$ internal
matching edges in that fiber. Denote the resulting fixed matching
on the new coordinates by $D_0$.

\paragraph{Selecting the random bundles.}
For each edge of $B_0$, the corresponding new block is a uniform
permutation matrix restricted to the zero-sum space, expressed
between the chosen bases, and the reverse block is its transpose.
We claim that the expected characteristic polynomial of this new
matrix, including $D_0$, equals the expected matching polynomial
of the following ordinary graph $J$. Use $r$ points per vertex of
$B$, the matching $D_0$, and independent uniform matchings of
$r$ points across every edge of $B_0$. This graph has maximum
degree $d$.

Here are details of the identity, following the minor method of
\cite{HPS}. For a single random block $U$, the expected product of
two minors with row and column sets $(I,J')$ and $(I',J'')$ is
zero unless $I=I'$ and $J'=J''$, in which case it is
$\binom r{|I|}^{-1}$. This includes minors of size zero.
Indeed the exterior powers of the standard representation of
the symmetric group on $l$ points are pairwise inequivalent and
irreducible. To see this directly, the $k$th power is spanned by
translates of the wedge of $e_i-e_{k+1}$ for $1\le i\le k$.
This wedge transforms by sign on the first $k+1$ points. In a lower
exterior power even of the full permutation representation there is
no such vector, since a basis subset omits two of the first $k+1$
points. At degree $k$ the sign space has dimension at most one,
since only the $k$-subsets of those points can occur and they
form one orbit. This proves the assertions by considering
intertwiners and their adjoints. Averaging an elementary matrix
between the two exterior powers thus gives zero in unequal degrees
and the trace divided by dimension times identity in equal degrees.
This proves the minor rule, unchanged by the fixed orthogonal
basis choices.

Expand the determinant in a random block and its transpose,
grouping terms by the row and column sets used in the two
directions. Alternation gives the corresponding two minors.
By the rule above only equal sets in forward coordinates survive.
For a choice of $k$ coordinates at each end the sign is $(-1)^k$:
the selected off-diagonal matrix in those coordinates has determinant
$(-1)^k$ times the squared minor, and the remaining determinant
is principal. This has exactly the weight of matching the two
chosen subsets onto one another in a uniform ordinary matching
of $r$ points, with the sign for $k$ matched edges. Repeat for
each independent block. The remaining principal determinant
contains only scalar diagonals and the disjoint edges of $D_0$,
and thus counts matchings in those remaining edges. This proves
the claimed identity.

For completeness, the matching polynomial
$\mu_J(x)=\sum_M(-1)^{|M|}x^{|J|-2|M|}$ is positive at $x>\varrho$.
Induct on induced subgraphs $H$ using
\[
 \frac{\mu_H(x)}{\mu_{H-i}(x)}
      =x-\sum_{j\sim_H i}\frac{\mu_{H-i-j}(x)}{\mu_{H-i}(x)} .
\]
Each subtracted ratio is below $1/\sqrt q$, since the vertex $j$
now has degree at most $q$. The right side is positive even at
degree $d$ and exceeds $\sqrt q$ at degree at most $q$,
proving both inductive assertions.

The expected characteristic polynomial is real rooted and there
is a realization with largest new eigenvalue no larger than its
largest root. To check the precise interlacing input, a uniform
permutation is a product of independent optional transpositions.
For example take the product in increasing order of $(i,i+1)$,
$1\le i<l$, including each with probability $i/(i+1)$ and acting
rightmost first. This sends $l$ uniformly onto all $l$ points.
Right multiplication by an independent uniform permutation of
the first $l-1$ points finishes the induction. Each optional
transposition on zero-sum coordinates is an optional reflection.
A random edge matrix is therefore a fixed real symmetric edge
matrix conjugated by a product of independent optional reflections
acting in one fiber. Different basis choices on the two ends only
change the fixed initial matrix and the axes of the reflections.
Theorem 4.2 of \cite{HPS} applies to the sum of these matrices
and the fixed symmetric term $D_0$, also after fixing any choices
and varying the probability of the next one. Thus the two
conditional polynomials at each step have common interlacing
\cite[Fact 2.16]{HPS}, and we may choose a branch not increasing
the largest root. The positivity just proved puts that root at
most $\varrho$. With this realization $A^+\le \varrho I$ on
$\mathbf1^\perp$, and the same holds for $A$.

\paragraph{The negative end.}
Write $H$ for the graph of the random bundles alone in this
realization. For $|W|\le n/2$, the upper spectral bound gives
$|\partial_A W|\ge(d-\varrho)|W|/2$, counting crossing edges.
Fiber counts of $W$ differ between any two fibers by at most
$|\partial_H W|$, by following a simple path of $B_0$ and using the
matchings along it. In particular at most
$2|W|/b+2|\partial_H W|$ vertices of $W$ lie in the two distinguished
fibers. This bounds all crossing edges of the fixed matching. Hence
\[
      |\partial_H W|\ge
           \tfrac13\big((d-\varrho)/2-2/b\big)|W| .
\]
The coefficient is strictly positive. Consequently $H$ is connected
and its unnormalized Laplacian has gap $\kappa_d>0$ uniformly by
the Cheeger inequality for graphs of bounded degree. The graph of $A$ is
nonbipartite because $H$ already fixes the bipartition up to reversal.

Given a unit vector $f$ in counting norm, flip its signs on one
part to obtain $y$, and let $z'=y-\bar y\mathbf1$.
Then $E=f^{\mathsf T}(dI+A)f$ is the sum of squared differences
of $y$ over cross edges and squared sums over internal edges.
In particular $E\ge\kappa_d\|z'\|^2$. Since the $2a$ internal
edges are disjoint, summing
$(2\bar y+z'_i+z'_j)^2\ge2\bar y^2-2((z'_i)^2+(z'_j)^2)$ over
them gives
\[
     E\ge 4a\bar y^2-2\|z'\|^2
       = (4a/n)(1-\|z'\|^2)-2\|z'\|^2 .
\]
Combining these bounds proves the claimed lower estimate.
Using $y=n^{-1/2}\mathbf1$ gives the stated upper estimate.
This completes the proof of Theorem~\ref{th:prescribed-defects}.

\begin{corollary}\label{cor:anydegree}
All conclusions of Theorem~\ref{th:seed} hold in every
fixed degree $d\ge3$.
\end{corollary}
\begin{proof}
Set $a=1$ in Theorem~\ref{th:prescribed-defects}, and
call the resulting graphs of increasing orders $m=b l$
our base graphs. They are connected and nonbipartite,
satisfy \eqref{eq:oneside}, and have
$\delta\asymp_d1/m$. These are precisely the properties
of $B_0$ used from the volume amplification step onward
in Theorem~\ref{th:seed}. Repeating those steps proves
the assertion.
\end{proof}

\section{Formal verification}
\label{sec:formal}
Most of the results of this paper have been formalized and proved in
Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib} (Lean v4.37.0, Mathlib
v4.37.0). The sources are distributed with the paper in the
ancillary folder \texttt{anc/lean}. They consist of 58 modules. They
build from source without warnings, contain no \texttt{sorry} and
declare no axioms, and the audit file \texttt{Audit.lean} reports
that each of the ten Lean theorems named below depends only on the
three standard axioms \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. A machine-checked proof certifies that the
formal statement follows from the axioms. It does not certify that
the formal statement says what the paper says, nor that the result
is new. We therefore record the correspondence and its limits.

\subsection{Biregular graphs}
The Lean theorem \texttt{O116.o116} has no hypotheses. It contains
Theorem~\ref{th:analytic}, in the form of the two displayed bounds
for both orientations and of the bounded window that follows from
them; the recurrence for the operators $Q_j$ and their multipliers
$g_j$; the density estimate and the bound on $\dim\ker M^*$ at the
end of Section~\ref{sec:bi-exceptional}; the factorization of the
two-step transition at the beginning of Section~\ref{sec:bi-edge};
and the stated properties of the six-vertex example of
Section~\ref{sec:bi-family}, namely that it is a connected simple
weakly Ramanujan bigraph of degrees $(9,3)$, the characteristic
polynomial of $MM^*$, and the existence of a positive squared
singular value below $(\sqrt8-\sqrt2)^2$.

Not formalized: Corollary~\ref{cor:gaussian}; the infinite family of
lifts of Section~\ref{sec:bi-family}, so that no formal statement
exhibits members of the class with $n\to\infty$; and odd times, the
formal distance being defined for pairs of steps only. The lower
side of the window is stated for widths not exceeding
$\lfloor\log_bn\rfloor$.

\subsection{Regular graphs}
The following Lean theorems have no hypotheses.
\begin{itemize}
\item \texttt{O115.expansionGoal} is Theorem~\ref{th:oneside}, and
\texttt{O115.weightedExpansionGoal} is its weighted form stated
after the proof.
\item \texttt{O115.vectorFilterGoal} is Theorem~\ref{th:vector}.
\item \texttt{O115.slowModeGoal} is Theorem~\ref{th:slowmode}
without its last sentence on bipartite graphs;
Lemma~\ref{lem:simple-bottom} is part of its proof. The projection $S$
is characterized there as an idempotent of trace one commuting with
the transposed transition matrix, on whose range that matrix acts
as $-\rho$.
\item \texttt{O115.nbCutoffGoal} is Corollary~\ref{cor:onesnb}.
\end{itemize}
The remaining Lean theorems are implications whose hypotheses are
theorems from the literature, stated formally but not proved
formally.
\begin{itemize}
\item \texttt{O115.lazyCutoff\_of} derives the Gaussian cutoff of the
half-lazy walk stated after Theorem~\ref{th:oneside} from
\cite[Corollary~1.13]{Alt}. The hypothesis is formulated for
sequences of connected $d$-regular graphs that are long-range
expanders with one constant, and its conclusion is the Gaussian
profile uniformly over starting vertices.
\item \texttt{O115.prescribedDefects\_of} derives
Theorem~\ref{th:prescribed-defects} from
\cite[Theorem~4.2]{HPS}, formulated as the real-rootedness of the
expected characteristic polynomial for finitely supported
independent rank-one unitary variables. The identity for minors and
the bound on the roots of the matching polynomial used in
Section~\ref{sec:prescribed-defects} are proved formally.
\item \texttt{O115.seed\_of} derives Theorem~\ref{th:seed} from
\cite[Theorem~4.2]{HPS} and \cite[Theorem~5.3]{MSS}. The formal
proof takes its base graphs from
Theorem~\ref{th:prescribed-defects} with one defect, as in
Corollary~\ref{cor:anydegree}, and not from the twin construction
used in the text for degrees three and four.
\item \texttt{O115.o115\_of} combines Theorem~\ref{th:oneside}, the
cutoff of the half-lazy walk, Corollary~\ref{cor:onesnb}, and
Corollary~\ref{cor:anydegree} for all finite $\alpha$, under the
three hypotheses just listed.
\end{itemize}

Not formalized: Corollary~\ref{cor:transitive} on vertex-transitive
graphs; Proposition~\ref{prop:amplitude}; and the
case $\alpha=\infty$ of Corollary~\ref{cor:anydegree} in degrees
other than three and four. The formal statement of
Theorem~\ref{th:seed} includes the later scale for $\alpha=0$.

\subsection{Checks of the formalization}
The formal statements were written down before the proofs, compared
with the written statements at that stage, and compared again with
the completed developments. These comparisons were made by AI
systems. They are not a substitute for review by human experts,
which this paper has not yet had. For the present distribution all
58 modules were rebuilt from source in one package against a cached
build of Mathlib; we did not rebuild Mathlib itself.

\section{Open problems}
\label{sec:open}
\begin{enumerate}
\item \emph{Constants.} The constants in Theorems~\ref{th:analytic},
\ref{th:oneside} and~\ref{th:slowmode} come from an iteration and
are not explicit. Altschuler's constant for two-sided Ramanujan
graphs is $1/(16q)$ \cite[Theorem~1.7]{Alt}. What is the best constant in
Theorem~\ref{th:oneside}, and can the tail $Ck^{-h}$ in
Theorem~\ref{th:analytic} be made explicit, as in the regular
two-sided case \cite[Theorem~1]{Grenfell}?
\item \emph{Approximate bounds.} The odd test uses the exact
position of the edge of the band. Do the results persist when the
upper bound holds up to $o(1)$, as for random regular graphs and
random lifts, or for all but $n^{o(1)}$ eigenvalues? In the
two-sided case such relaxations are treated in \cite{LP}.
\item \emph{The profile after the first scale.}
Proposition~\ref{prop:amplitude} restricts the worst-start profile
of the nonbacktracking walk to the form
$\frac12B e^{-\alpha(s-1)}$ with $e^{-\alpha}\le B\le1$. Which
values of $B$ occur?
\item \emph{Vertex walks on bigraphs.} Under the adj-Ramanujan
condition the Gaussian profile of the simple random walk holds with
an error term \cite[Theorem~6]{Grenfell}. Does this hold for weakly Ramanujan
bigraphs?
\item \emph{Equal degrees.} Theorem~\ref{th:analytic} assumes
$K>k$, and the argument uses this through the positivity of
$c(1)$. The case $K=k$ is the regular bipartite case, where the
hypothesis is two-sided by symmetry. Is there a statement uniform
in the ratio $K/k$?
\item \emph{Formalization.} The half-lazy cutoff and the
constructions are formalized conditionally on theorems of
\cite{Alt}, \cite{MSS} and \cite{HPS}. Formalizing these would make
the corresponding results unconditional.
\end{enumerate}

\section*{Statement on the use of artificial intelligence}
This research was carried out with extensive assistance from
artificial-intelligence systems, principally OpenAI Codex. Most of
the conjectures and of the mathematical proofs were generated by
artificial-intelligence systems. The human author chose the initial
research goals, took part in a number of research decisions, and
provided intuitive suggestions during the course of the work. In
addition, the first draft of this manuscript and the Lean
formalization were produced by artificial-intelligence systems
(Antigravity and Claude).

\end{document}